\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,geometry,listings,tikz,hyperref}
\input{glyphtounicode}
\hypersetup{hidelinks,pdfauthor={Maurice Lenoir},pdftitle={Hypergeometric Sheaves with Finite Monodromy: A Carry-Graph Algorithm and the Ene Product}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\F}{\mathbb F}\newcommand{\Q}{\mathbb Q}\newcommand{\Tr}{\operatorname{Tr}}
\title{Hypergeometric Sheaves with Finite Monodromy:\\ A Carry-Graph Algorithm and the E\~ne Product}
\author{Maurice Lenoir}
\date{December 2026}
\begin{document}\maketitle
\begin{abstract}
We express the integrality criterion for finite monodromy in the big Witt ring and develop an exact weighted carry-graph algorithm for digit inequalities arising from Mellin transforms of exponential sums. The spectral formulation is equivalent to the classical criterion, whereas the graph provides a specialized effective bound independent of the large Adams ranks in general effective Chebotarev arguments. We treat the rank 23 hypergeometric example with Conway group $Co_2$, all ordinary monomial Airy sheaves of degree at most ten, and the quadratically twisted rank seven example in characteristics three and thirteen. Finiteness certificates are separated from group identification, for which existing classification theorems are used.
\end{abstract}
\section*{Introduction}
Finite monodromy is an exceptional phenomenon in families of exponential sums: after normalization to weight zero, it forces the Frobenius spectra to be cyclotomic and the distribution of traces to be supported on a finite set. The problem is both arithmetic and representation-theoretic. In particular, deciding finiteness should be distinguished from recognizing a particular finite group. Katz's criterion reduces the former problem to integrality over all finite extensions (see \cite{katz,rigid,effective}). Rojas-Le\'on gives general effective bounds \cite{effective} and, for monomial Airy sums, digit inequalities \cite{airy}. The general bounds can be enormous even in relatively small rank.

A central distinction between the present approach and the group-theoretic
methods used in many monodromy computations deserves emphasis. In the latter
methods, one typically starts from structural information on the possible
algebraic monodromy groups, viewed as subgroups of $\mathrm{SL}_n$ when the
determinant is trivial. Local monodromy, irreducibility, invariant tensors
and the representation theory of these groups are used to restrict the list
of candidates. In exceptional characteristics, additional computations,
often tailored to the particular candidate groups, may be required to rule
out positive-dimensional monodromy and to identify the finite group that
actually occurs. The rank-seven family studied by Katz~\cite{g2}, in
characteristics $3$ and $13$, is a particularly instructive example of this
strategy.

Our approach to the finiteness problem proceeds in the opposite direction.
Starting from the trace function, its Mellin transform and the valuations
of Gauss sums, we reduce the integrality condition to a system of digit
inequalities. A finite weighted carry graph encodes these inequalities
simultaneously over all extension degrees. A certificate of nonnegative
cycle weights proves finiteness directly, without first identifying a
candidate monodromy group, classifying algebraic subgroups of
$\mathrm{SL}_n$, or computing their tensor invariants. When the digit
criterion is necessary as well as sufficient, the graph also provides a
decision procedure for finiteness. When it is only sufficient, the failure
of the graph test is not by itself a proof of infinite monodromy.

The novelty claimed here is not the integrality criterion itself, nor the
use of Gauss-sum valuations in place of group classification (see, in
particular, \cite[Section 14.7]{g2hypergeom}), but their effective
implementation through a uniform finite-state algorithm. The e\~ne product
and the big Witt ring provide the spectral framework for the criterion;
the carry graph is the mechanism that makes the digit inequalities
effectively verifiable. The identification of the resulting finite groups
is a separate problem, for which we use existing results.

Our purpose is to exploit two complementary structures. The e\~ne product on reciprocal characteristic polynomials expresses tensor products by multiplication of spectral ghosts, equivalently Witt ghosts after inversion \cite{ene,bpr,witt}. The Mellin transform then converts integrality into inequalities for digit sums via Stickelberger's theorem. For the families considered here, these inequalities are recognized by a finite weighted automaton. A shortest-path potential certifies infinitely many inequalities simultaneously; a negative cycle gives a counterexample. This is a different effective mechanism from bounding the degree of points needed to recognize a virtual Adams character by Chebotarev. We do not claim a new classification of Airy groups, nor a replacement for finite-group classification in the exceptional examples.

\section{From Gauss sums to $\ell$-adic sheaves}\label{sec:history}
The classical Gauss sums lie at the origin of the study of exponential sums over finite fields. For example, Gauss's quadratic sum
\[
 \sum_{x\in\F_p}\exp(2\pi i x^2/p)
\]
for an odd prime $p$ is equal to $\sqrt p$ if $p\equiv1\pmod4$ and to $i\sqrt p$ if $p\equiv3\pmod4$, with the positive real square root. More generally, if $K=\F_{q^f}$, $\psi_K$ is a nontrivial additive character and $\chi_K$ a multiplicative character of $K^\times$, one writes
\[
 g_K(\chi_K,\psi_K)=\sum_{x\in K^\times}\chi_K(x)\psi_K(x).
\]
For nontrivial $\chi_K$, its absolute value is $\sqrt{|K|}$. In the twentieth century, sums such as the Kloosterman sums became central objects in analytic number theory. The development of $\ell$-adic cohomology and Deligne's proof of the Weil conjectures provided a geometric framework for both the estimates and the variation of these sums. Katz's monodromy theory made it possible to study their distributions and the exceptional cases in which the underlying monodromy groups are finite \cite{deligne,katz,rigid,kt}.

A common interpretation is furnished by Fourier transformation on commutative algebraic groups. Let $G$ be such a group over $\F_q$, let $\ell\ne p=\operatorname{char}\F_q$, and let $\mathcal F$ be an $\ell$-adic sheaf on $G$. Its trace function over $K$ is
\[
 t_{\mathcal F,K}(x)=\Tr(\mathrm{Frob}_{K,x}\mid\mathcal F_{\bar x}).
\]
For a character $\xi$ of the finite abelian group $G(K)$ the (unnormalized) Fourier transform is
\[
 \widehat t_{\mathcal F,K}(\xi)=\sum_{x\in G(K)}t_{\mathcal F,K}(x)\xi(x).
\]
When $\xi$ is realized by a rank-one character sheaf $\mathcal L_\xi$ over $K$, the Grothendieck trace formula identifies this sum with the alternating trace of Frobenius on $R\Gamma_c(G_{\bar K},\mathcal F\otimes\mathcal L_\xi)$. Thus Fourier coefficients are themselves cohomological traces. For complexes, the trace function is understood as an alternating trace.

On $\mathbb G_a$, extend a Kummer sheaf $\mathcal L_\chi$ from $\mathbb G_m$ by zero. Its additive Fourier transform at $a\in K$ has trace, up to the conventional shift sign,
\[
 \sum_{x\in K^\times}\chi_K(x)\psi_K(ax).
\]
For $a\ne0$ this is $\chi_K(a)^{-1}g_K(\chi_K,\psi_K)$. Similarly, the classical Kloosterman sum
\[
 \mathrm{Kl}_{2,K}(t)=\sum_{x\in K^\times}\psi_K(x+t/x)
 =\sum_{y\in K^\times}\psi_K(1/y)\psi_K(ty)
\]
is an additive Fourier transform of the trace function of the extension by zero of the Artin--Schreier sheaf with phase $1/y$. The Fourier--Deligne transform geometrizes these identities as families over the dual affine line \cite{laumon,katz}. With the shift $[1]$, its trace is the negative of the displayed unnormalized sum.

On $\mathbb G_m$, the analogous finite-group Fourier transform is the Mellin transform. In particular the Mellin transform of $\mathrm{Kl}_{2,K}$ is
\[
 \sum_{t\in K^\times}\mathrm{Kl}_{2,K}(t)\chi_K(t)
 =g_K(\chi_K,\psi_K)^2,
\]
by substituting $t=xy$. More general hypergeometric sums arise from multiplicative convolutions of character-twisted Artin--Schreier trace functions and their inverses under the inversion map on $\mathbb G_m$ (with the appropriate character and phase conventions). Their Mellin transforms are products of Gauss sums. This Fourier/Mellin viewpoint is the starting point of the digit inequalities studied below. It is distinct from the spectral e\~ne product, which describes tensor products rather than convolution of functions on the parameter group.

\section{A geometric criterion for finite monodromy}\label{sec:geometric}
Consider a family of exponential sums, for instance
\[
 S_f(t)=\sum_{x\in\F_{q^f}}\psi_{\F_{q^f}}(h_t(x)),
\]
where the additive character is obtained from a fixed character over the base field by the trace map. Suppose that the associated lisse sheaf has rank $n$, is pure of weight one and has trace $-S_f(t)$, as in the usual Airy situation. After a constant twist of weight minus one, its trace becomes
\[
 s_f(t)=-q^{-f/2}S_f(t)=\Tr(\Theta_{f,t})
 =\sum_{i=1}^n\alpha_i,\qquad |\alpha_i|=1.
\]
Here $\Theta_{f,t}$ is the normalized Frobenius, viewed through a fixed complex embedding. The precise sign and twist depend on the sheaf in question; in particular a normalization by a Gauss sum is often more natural. All normalized traces lie in the closed complex disk of radius $n$.

Fix the characteristic and the base field $\F_q$. Let $X$ be a smooth geometrically connected curve over $\F_q$ and let $\mathcal H$ be the normalized lisse sheaf of rank $n$. Assume that it is geometrically irreducible, defined over a finite extension $L$ of $\Q_\ell$, pure of weight zero at every complex embedding (with algebraic Frobenius eigenvalues), and that its arithmetic determinant has finite order. Let $G_{\rm geom}$ and $G_{\rm arith}$ be the Zariski closures of its geometric and arithmetic monodromy representations. Consider the subset
\[
 \Sigma=\bigcup_{f\ge1}\{s_f(t):t\in X(\F_{q^f})\}\subset\mathbb C.
\]
\begin{proposition}\label{prop:geometric}
The following conditions are equivalent:
\begin{enumerate}
 \item $G_{\rm geom}$ is finite.
 \item $G_{\rm arith}$ is finite.
 \item The set $\Sigma$ is finite.
 \item All Frobenius traces over all finite extensions are algebraic integers.
 \item All Frobenius eigenvalues are roots of unity.
\end{enumerate}
\end{proposition}
\begin{proof}
If $G_{\rm geom}$ is finite, a power of an arithmetic Frobenius centralizes it, since the automorphism group of a finite group is finite. Geometric irreducibility and Schur's lemma imply that this power is scalar; the finite-order determinant makes the scalar a root of unity. The arithmetic image, an extension of the geometric image by a procyclic quotient generated topologically by Frobenius, is therefore finite. This proves (1)$\Rightarrow$(2), and (2) immediately implies (1), (3), (4) and (5).

Conversely, suppose $\Sigma$ is finite. By Chebotarev density the trace takes only finitely many values on $G_{\rm arith}$: the trace is regular, and the Frobenius conjugacy classes are Zariski dense. The group is reductive in the sense that its identity component is reductive, by irreducibility and faithfulness of the defining representation. On the identity component the trace is constant, equal to $n$. On a maximal torus it is a sum of characters with positive integral multiplicities. Independence of distinct characters implies that all the occurring characters are trivial. Faithfulness forces the maximal torus to be trivial, so the connected reductive identity component is trivial. Hence (3)$\Rightarrow$(2).

Suppose now that (4) holds. Fix one Frobenius $\Theta$ with eigenvalues $\alpha_i$. The traces of all its powers are again Frobenius traces, obtained by passing to extensions of the field of definition of the point. In a completion of a splitting number field at any finite place, the power series
\[
 \sum_{j\ge1}\Tr(\Theta^j)T^j
 =\sum_{i=1}^n\frac{\alpha_iT}{1-\alpha_iT}
\]
converges on the open unit disk. An eigenvalue of absolute value greater than one would produce a pole in that disk on the right, with no possible cancellation: equal eigenvalues contribute their positive multiplicity in characteristic zero and distinct eigenvalues have distinct poles. Thus every eigenvalue is integral at every finite place. Purity and Kronecker's theorem imply that it is a root of unity. This proves (4)$\Rightarrow$(5).

Finally, in (5) all eigenvalues have local degree at most $n[L:\Q_\ell]$ over $\Q_\ell$. There are only finitely many roots of unity of bounded local degree: the prime-to-$\ell$ part of their order divides $\ell^a-1$ for some bounded residue degree $a$, and the $\ell$-primary part is bounded by the ramification degree of the corresponding cyclotomic extension. Consequently there are only finitely many possible eigenvalues and hence finitely many possible traces. This proves (5)$\Rightarrow$(3).
\end{proof}

The proposition gives a geometric reformulation of Katz's integrality criterion \cite{katz,rigid,effective,airy}. Finite monodromy is reflected in the discreteness in the strong sense of a finite set of possible values of the normalized sums in the complex plane. The use of all finite extensions, rather than a single finite field, is essential. The following schematic illustration contrasts finite monodromy with the trace image of the compact group $SU(3)$ associated with monodromy of type $SL_3$.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=0.87cm,y=0.87cm]
 \begin{scope}
 \draw[gray!45,->] (-3.35,0)--(3.55,0) node[right]{$\Re$};
 \draw[gray!45,->] (0,-3.15)--(0,3.35) node[above]{$\Im$};
 \draw[gray!45,dashed] (0,0) circle (3);
 \foreach \a in {0,30,...,330} {\fill[blue!65!black] (\a:2.7) circle (1.8pt);}
 \foreach \a in {0,45,...,315} {\fill[blue!65!black] (\a:1.35) circle (1.8pt);}
 \fill[blue!65!black] (0,0) circle (1.8pt);
 \node at (0,-3.65) {Finite monodromy};
 \end{scope}
 \begin{scope}[xshift=8.5cm]
 \draw[gray!45,->] (-3.35,0)--(3.55,0) node[right]{$\Re$};
 \draw[gray!45,->] (0,-3.15)--(0,3.35) node[above]{$\Im$};
 \draw[fill=blue!10,draw=blue!65!black,thick] plot[domain=0:360,samples=181,smooth,variable=\t] ({2*cos(\t)+cos(2*\t)},{2*sin(\t)-sin(2*\t)}) -- cycle;
 \node at (0,-3.65) {Monodromy of type $SL_3$};
 \end{scope}
\end{tikzpicture}
\caption{Qualitative illustration: a hypothetical finite trace set (not numerical data) and the trace image of $SU(3)$, bounded by the deltoid $2e^{i\theta}+e^{-2i\theta}$.}
\end{figure}

The arithmetic condition in Proposition~\ref{prop:geometric} is the bridge to the spectral formulation: the traces over extensions are precisely the power sums of the eigenvalues of a single Frobenius. The next section makes this relation explicit through the big Witt ring and the e\~ne product.

\section{Witt spectra and the effective criteria}\label{sec:witt}
Let $X/\F_q$ be smooth and geometrically connected and $\mathcal H$ a geometrically irreducible lisse $\overline{\Q}_\ell$-sheaf of rank $n$, pure of weight zero at every complex embedding (in the sense of \cite{deligne}). Assume its Frobenius polynomials have coefficients in a fixed number field $E$ and its arithmetic determinant has finite order. For $t\in X(\F_{q^f})$ put
\[
 P_{f,t}(T)=\det(1-T\mathrm{Frob}_{f,t}),\qquad
 w_j(P)=-j[T^j]\log P=\sum_i\alpha_i^j.
\]
The identity $w_j(P_{f,t})=w_1(P_{fj,t})$ is essential: the ghosts are not independent observations. On reciprocal characteristic polynomials, we use the e\~ne ring convention of \cite{ene,bpr}: addition is ordinary multiplication of series and the spectral product is
\[
 P\star Q=\prod_{i,k}(1-\alpha_i\beta_kT),\qquad w_j(P\star Q)=w_j(P)w_j(Q).
\]
\paragraph{Convention and the big Witt ring.}
In the usual series model of the big Witt ring $W(R)$, the ghost map is $g_j(F)=j[T^j]\log F$ and the Witt product, denoted $*_W$, satisfies
\[
 (1-aT)^{-1} *_W (1-bT)^{-1}=(1-abT)^{-1}.
\]
Barsky, P\'erez-Marco and Ramis \cite[Theorem 14, Sections 5--7]{bpr} identify the big Witt ring with the twisted e\~ne ring: $F *_W G=(F\star G)^{-1}$. In particular, the inversion map $P\mapsto P^{-1}$ is the ring isomorphism from our polynomial convention to the standard Witt convention (see also \cite{witt}). Thus
\[
 (P\star Q)^{-1}=P^{-1} *_W Q^{-1},\qquad g_j(P^{-1})=w_j(P).
\]
In this precise sense the spectral e\~ne product is standard Witt multiplication transported to reciprocal characteristic polynomials. No change of sign occurs in the spectral ghost identities used below. This also distinguishes the tensor operation from multiplication of the polynomials, which represents direct sum.

The Adams operation $\psi^m$ replaces each $\alpha_i$ by $\alpha_i^m$. Exterior powers satisfy $w_j(\lambda^aP)=e_a(\alpha_1^j,\ldots,\alpha_n^j)$, in particular
\[
 w_j(\lambda^3P)=(w_j^3-3w_jw_{2j}+2w_{3j})/6.
\]
These identities hold in characteristic zero even when the base finite field has characteristic three.
The argument in Proposition~\ref{prop:geometric} also proves the following local-to-global spectral statement, without any monodromy assumptions.
\begin{lemma}\label{lem:ghost}For a polynomial $P=\prod(1-\alpha_iT)$ with algebraic coefficients, all ghosts are algebraic integers if and only if all $\alpha_i$ are algebraic integers.\end{lemma}
\begin{proof}The reverse implication is immediate; the forward implication is the nonarchimedean power-series argument in the proof of Proposition~\ref{prop:geometric}, applied to the sequence of ghosts.\end{proof}
\begin{theorem}\label{thm:witt}Under the hypotheses above, the five equivalent conditions of Proposition~\ref{prop:geometric} are also equivalent to the integrality of all ghosts of every Frobenius polynomial.\end{theorem}
\begin{proof}The base-change identity identifies the two trace and ghost integrality tests. Equivalently, Lemma~\ref{lem:ghost} and purity give cyclotomicity of all eigenvalues by Kronecker's theorem. For the other implications apply Proposition~\ref{prop:geometric}.\end{proof}
Arithmetic semisimplicity suffices for the implication from finite trace set to finite arithmetic monodromy; without it an infinite unipotent extension can have constant ghosts. Finite geometric monodromy alone does not control an arbitrary constant twist.

Rojas-Le\'on's effective theorem \cite{effective}, Proposition 8, replaces the universal quantifier by a degree bound on a curve. Write
\[
 M=\mathrm{lcm}\{m:[E(\zeta_m):E]\le n\},\quad
 R=\sum_{\substack{0\le i<n\\i\ \mathrm{even}}}\binom{n+M-i-1}{M}\binom{M-1}{i}.
\]
Here $R$ is the rank of the positive part of the hook-Schur decomposition of the Adams operation (zero binomial coefficients are understood). The cyclotomic condition is exactly $\psi^M P=(1-T)^n$, or $P\mid(1-T^M)^n$. The latter exponent is needed for repeated eigenvalues. Effective Chebotarev applied to the two effective parts of the virtual Adams character gives the sufficient degree
\[
 B=2R+\lfloor2\log_q^+(2R^2(b_1(X)+e))\rfloor,
\]
where $e$ is a sum of upper bounds for the largest breaks at the boundary. Theorem 11 of \cite{effective} further converts this into a trace-integrality test. Its local ingredient (Lemma 9) is that in a $p$-adic field of ramification index $h$, $n$ eigenvalues are integral if their first $n(1+\lfloor h(1-p^{-a})/(p-1)\rfloor)$ power sums are integral, with $a=\lfloor\log_p n\rfloor$. Indeed, raise the eigenvalues to the power $m=1+\lfloor h(1-p^{-a})/(p-1)\rfloor$; Newton identities show that $k!$ times the $k$th elementary symmetric function is integral. If the least valuation of an eigenvalue were negative, the product of those with least valuation would force the corresponding elementary symmetric function of the powered eigenvalues to have valuation at most $-mk/h$, contradicting $v_p(k!)/k\le (1-p^{-a})/(p-1)$. A splitting-field ramification bound and base change then give the trace test. The e\~ne notation makes the Adams computation symbolic but does not reduce $R$ in the Chebotarev theorem. The improvement below comes from a different use of the arithmetic structure.

\section{Hypergeometric sums and a finite graph}
We first consider the family of Katz, Rojas-Le\'on and Tiep \cite{co2}. Let $N>D>1$, $(N,D)=1$, $p\nmid ND$. Over $K=\F_{p^f}$, $Q=|K|$, its weight-zero trace is
\[
 S_K(t)=Q^{-1}\sum_{u\in K,v\in K^\times}\psi_K(tu^D/v^N-Du+Nv),\quad t\ne0.
\]
The sheaf has rank $N$, is geometrically irreducible and has finite-order arithmetic determinant by \cite{co2}. Let $g(\chi)=\sum_{z\ne0}\chi(z)\psi_K(z)$. For $\chi\ne1$, the Mellin transform of $S_K$ is, by substituting $z=tu^D/v^N$,
\[
 Q^{-1}\chi^{-D}((-D)^{-1})\chi^N(N^{-1})g(\chi)g(\chi^{-D})g(\chi^N).
\]
For $\chi=1$ the transform is $-1$: the $u=0$ contribution is $-(Q-1)/Q$, and the other contribution is $-1/Q$. Mellin inversion divides only by $Q-1$, a $p$-adic unit. Away from $p$ the traces are already integral. Stickelberger's formula \cite{stick,katz}, with $s_p$ the digit sum and $m=p^f-1$, gives the equivalent test
\begin{equation}\label{ineq} s_p(A)+s_p(NA\bmod m)+s_p(-DA\bmod m)\ge f(p-1),\quad 0<A<m.
\end{equation}
Here residues are in $[0,m-1]$; the trivial Gauss sum is $-1$. The formula is valid at every place above $p$ by permuting characters. This is the Kubert inequality $V_p(x)+V_p(Nx)+V_p(-Dx)\ge1$, with $V_p(A/m)=s_p(A)/(f(p-1))$.
\begin{theorem}The sheaf has finite monodromy if and only if the following graph has no negative cycle. Its vertices are $(c,d)\in[0,N-1]\times[0,D-1]$ (integer coordinates); for each digit $a\in[0,p-1]$ the edge to $(c',d')$ is defined by
\[
 Na+c=pc'+b,\quad Da+d=pd'+h,\quad 0\le b,h<p,
\]
with weight $a+b-h$. Equivalently, it suffices to test \eqref{ineq} for $f\le ND$, or to exhibit an integer potential $L$ with $w+L(c,d)-L(c',d')\ge0$ on every edge.\end{theorem}
\begin{proof}On a closed walk of length $f$, summing the carry equations multiplied by $p^i$ gives $NA=B+mc_0$, $DA=H+md_0$, where $A,B,H$ are the integers represented by the respective digit words. Its weight is $s_p(A)+s_p(B)-s_p(H)$. For $0<A<m$ the minimum is attained with $B=NA\bmod m$ and $H$ the representative of $DA$ in $[1,m]$. Both initial carries are in range, and ordinary division reconstructs the closed walk. Since $m-H=(-DA\bmod m)$, this minimum is the left side of \eqref{ineq} minus $f(p-1)$. For $A=0$ the weight is zero, and for $A=m$ it is $f(p-1)$, so neither endpoint gives a spurious obstruction. Every negative closed walk contains a negative simple cycle, of length at most $ND$. Finally, add a source with zero-weight edges to every vertex. In the absence of negative cycles its shortest-path distances give the required integer potential; conversely summing the potential inequalities around a cycle proves nonnegativity.\end{proof}
Bellman--Ford \cite{bf} costs $O(p(ND)^2)$ integer operations and a supplied certificate costs $pND$ checks. A negative cycle gives a Mellin character violating integrality and therefore a nonintegral trace in the same extension. The degree bound is thus genuinely a trace bound for this family, not just a bound for Gauss products.

More generally, whenever a hypergeometric Mellin test is a sum of signed digit sums of fixed affine linear forms modulo $p^f-1$, one can take a product of carry states, with a phase coordinate for periodic digits of rational character shifts. Edges encode simultaneous Euclidean divisions and weights encode the inequality. A proof of equivalence must handle the zero residue, the trivial character terms, and the admissible initial and final phases. We establish the exact bound here for the displayed family, not a universal bound for arbitrary hypergeometric sheaves.
\section{The Conway group example}
For $(p,N,D)=(3,23,4)$ the graph has 92 vertices and 276 edges. The following potential (rows indexed by $c$, columns by $d$) is a certificate:
\[
\begin{array}{r|rrrr@{\qquad\quad}r|rrrr}
 c\backslash d&0&1&2&3&c\backslash d&0&1&2&3\\\hline
0&-3&0&0&0&12&0&-2&-1&0\\1&-4&0&0&0&13&0&-1&-2&0\\2&-3&0&0&0&14&0&-1&-3&0\\3&-4&0&0&0&15&0&-1&-2&0\\4&-3&0&0&0&16&0&0&-3&0\\5&-4&0&0&0&17&0&0&-4&0\\6&-2&-2&0&0&18&0&0&0&-2\\7&-2&-3&0&0&19&0&0&0&-3\\8&0&-4&0&0&20&0&0&0&-2\\9&0&-3&0&0&21&0&0&0&-3\\10&0&-4&0&0&22&0&0&0&-2\\11&0&-5&0&0&&&&&
\end{array}
\]
For example, $(c,d,a)=(11,1,0)$ gives
\[
 23\cdot0+11=3\cdot3+2,\qquad 4\cdot0+1=3\cdot0+1.
\]
Thus $(c',d')=(3,0)$ with remainders $(b,h)=(2,1)$, weight $w=0+2-1=1$, and reduced weight
$1+L(11,1)-L(3,0)=1-5+4=0$. All 276 inequalities are verified by the exact integer algorithm in Section~7.

The traces are rational: $(u,v)\mapsto(-u,-v)$ conjugates the additive character, and the real subfield of $\Q(\zeta_3)$ is rational. Newton identities give $E=\Q$. In rank 23 the general Adams exponent is
\[
 M=2^5 3^3 5^2 7\cdot11\cdot13\cdot17\cdot19\cdot23=160626866400.
\]
Already $R\ge\binom{M+22}{22}>3\cdot10^{225}$, so the published cyclotomic bound exceeds $6\cdot10^{225}$. The trace bound is at least as large. The resulting comparison concerns the general-purpose bound of \cite{effective}, not the much more specialized original digit proof in \cite{co2}. Our sufficient trace degree is 92, and no enumeration of points of degree 92 is required. These are comparisons of guaranteed bounds, not lower bounds on all conceivable effective methods. The reduction does not follow from rewriting the Adams operation in Witt notation; it follows from the Mellin digit inequality and the finite state space.

For identification, the seven ghosts at $t=-1$ are $(0,-2,0,2,0,-2,7)$, as in \cite[Section 4]{co2}. They can be computed by counting the absolute traces of the phase in $K$: if $C_i$ counts phase trace $i\in\F_3$, then $C_1=C_2$ and $w_f=(C_0-C_1)/3^f$. The corresponding truncated Witt polynomial is
\[
 P_{1,-1}(T)\equiv(1+T^2)(1-T^7)\pmod{T^8}.
\]
This is not a factorization of the full polynomial. The group recognition theorem of \cite{co2}, together with its primitivity and determinant results, identifies the arithmetic group as $Co_2$ in dimension 23. Its nontrivial geometric normal subgroup is the whole group by simplicity. The Kummer pullback of degree 23 has the same geometric group, since a simple nonabelian group has no nontrivial cyclic quotient. The graph replaces the integrality proof, not this recognition theorem.
\section{Ordinary Airy sheaves}
Let $p\nmid d$, $d\ge3$. The normalized Fourier transform (see \cite{laumon}) of $\mathcal L_{\psi(x^d)}$ has rank $d-1$, trace $-p^{-f/2}\sum_x\psi_K(x^d+tx)$, and slope $d/(d-1)$. Rojas-Le\'on's theorem \cite{airy} gives finiteness if and only if
\begin{equation}\label{airyineq}s_p([dA]^+)\le s_p(A)+f(p-1)/2\quad(0<A<p^f-1),\end{equation}
for every $f$, where $[y]^+$ denotes the representative in $[1,p^f-1]$. The positive representative is essential when the powered character becomes trivial. The proof in \cite{airy} uses Mellin transforms, Hasse--Davenport \cite{hd} and Stickelberger \cite{stick}. Unlike the preceding three-Gauss-product family, Mellin transforms here can contain sums of Gauss products; one must not infer the same finite trace-degree bound without additional arguments.
\begin{theorem}Construct a graph with vertices $0,\ldots,d-1$ and edges $da+c=pc'+b$, $0\le a,b<p$, of weight $p-1+2(a-b)$. Finiteness is equivalent to absence of negative cycles, or to \eqref{airyineq} for $f\le d$. The graph can be compressed to at most $d^2$ edges and solved in $O(d^3)$ integer operations.\end{theorem}
\begin{proof}Summation along a closed walk yields $dA=B+(p^f-1)c_0$. For interior $A$ the minimum weight is obtained by $B=[dA]^+$, realized by the initial carry $(dA-B)/(p^f-1)$. For the two extreme words $A=0,p^f-1$, the weight is nonnegative. The cycle and potential argument is identical to the preceding theorem. For fixed endpoints $c,v$, the admissible digits form the interval
\[
 \max(0,\lceil(pv-c)/d\rceil)\le a\le
 \min(p-1,\lfloor(p(v+1)-1-c)/d\rfloor).
\]
The weight $p-1+2(pv-c-(d-1)a)$ decreases with $a$, so retain only the largest digit in each nonempty interval. This preserves negative cycles and potential inequalities. Bellman--Ford gives the stated complexity, excluding bit complexity.\end{proof}
For $p\ge2d+1$, write $p=kd+j$, $k\ge2$, $1\le j<d$. The loop with $c=0,a=k$ has weight $j-1-k(d-2)<0$. Thus only finitely many primes need testing for fixed $d$. For $3\le d\le10$ there are 33 candidate pairs. The following table gives all sixteen positive cases, with explicit potentials and geometric groups. Group identification uses Katz--Tiep \cite[Theorems 10.2.6--10.2.7]{kt}, not the graph.
\begin{center}\small
\setlength{\tabcolsep}{6pt}\begin{tabular}{rr@{\hspace{12pt}}l@{\hspace{12pt}}l}\toprule
$d$&$p$&Potential&$G_{\rm geom}$\\\midrule
3&2&$(-1,0,0)$&$Q_8$\\
3&5&$(-2,0,0)$&$SL_2(5)$\\
4&3&$(-2,0,0,0)$&$3_+^{1+2}$\\
4&7&$(-4,-2,0,0)$&$PSL_2(7)$\\
5&2&$(-2,-1,-1,0,0)$&$2_-^{1+4}$\\
5&3&$(-2,-2,0,0,0)$&$SL_2(9)$\\
6&5&$(-4,-2,0,0,0,0)$&$5_+^{1+2}$\\
6&11&$(-8,-6,-4,-2,0,0)$&$PSL_2(11)$\\
7&3&$(-4,-2,-2,-2,-2,0,0)$&$SU_3(3)$\\
7&5&$(-4,-6,-4,-2,0,-2,0)$&$2.J_2$\\
7&13&$(-10,-8,-6,-4,-2,0,0)$&$SL_2(13)$\\
8&7&$(-6,-4,-2,0,0,0,0,0)$&$7_+^{1+2}$\\
9&2&$(-3,-2,-1,-1,-2,0,-1,0,0)$&$2_-^{1+6}$\\
9&17&$(-14,-12,-10,-8,-6,-4,-2,0,0)$&$SL_2(17)$\\
10&3&$(-4,-2,-2,-2,0,0,-2,0,0,0)$&$3_+^{1+4}$\\
10&19&$(-16,-14,-12,-10,-8,-6,-4,-2,0,0)$&$PSL_2(19)$\\\bottomrule
\end{tabular}\end{center}
Here the odd-prime extraspecial groups have exponent $p$, and the minus sign in characteristic two denotes quaternionic type. The other seventeen candidate pairs are excluded by the following explicit witnesses; $W=f(p-1)+2(s_p(A)-s_p(B))$ and $B=[dA]^+$.
\begin{center}\setlength{\tabcolsep}{9pt}\begin{tabular}{rr|rrrr}\toprule $d$&$p$&$f$&$A$&$B$&$W$\\\midrule
4&5&1&1&4&-2\\5&7&1&1&5&-2\\6&7&1&1&6&-4\\7&2&3&1&7&-1\\7&11&1&1&7&-2\\8&3&2&1&8&-2\\8&5&1&1&4&-2\\8&11&1&1&8&-4\\8&13&1&1&8&-2\\9&5&3&11&99&-4\\9&7&1&2&6&-2\\9&11&1&1&9&-6\\9&13&1&1&9&-4\\10&7&4&205&2050&-6\\10&11&1&1&10&-8\\10&13&1&1&10&-6\\10&17&1&1&10&-2\\\bottomrule\end{tabular}\end{center}
Katz--Tiep's classification has four families: $d=q+1$, $d=(q+1)/2$ for odd $q$, $d=(q^m+1)/(q+1)$ for odd $m\ge3$, with $q$ a power of $p$, and the sporadic pair $(p,d)=(5,7)$. The first yields Heisenberg or extraspecial groups, the second Weil representations of $SL_2(q)$ or its projective quotient, the third unitary Weil representations, and the last the double cover of Hall--Janko. The graph supplies a uniform decision procedure without using these families, including a seven-state certificate for the sporadic case. It does not improve the classification itself. For the infinite cases the known geometric group is $Sp_{d-1}$ for odd $d$ and $SL_{d-1}$ for even $d$ \cite{airy}. For $d=2$, completing the square gives a rank-one Artin--Schreier sheaf with geometric group $\mu_p$ for every odd $p$. If $d=p^a e$ with $p\nmid e$, the trace identity $\psi_K(x^d)=\psi_K(x^e)$ reduces the problem to degree $e$; $e=1$ gives a punctual Fourier transform, not a lisse Airy sheaf of positive rank.

\section{The exceptional rank-seven orthogonal family}
The ordinary Airy sheaf of degree seven has rank six. The $G_2$ example is instead the Fourier transform of $j_!(\mathcal L_\chi\otimes\mathcal L_{\psi(x^7)})$, where $\chi$ is quadratic and $j:\mathbb G_m\hookrightarrow\mathbb A^1$. For $p\ne2,7$ its rank is seven, by Grothendieck--Ogg--Shafarevich. Write $S_K(t)=\sum_{x\ne0}\chi_K(x)\psi_K(x^7+tx)$ and normalize the trace as $-S_K(t)/A_K$, where $A_K=-g_K(\chi_K; -7)$ is the negative quadratic Gauss sum with additive phase $-7x$. Hasse--Davenport \cite{hd} gives $A_K=A_{\F_p}^f$ and $A_K^2=\chi_K(-1)|K|$. This normalization is pure of weight zero. Fourier simplicity gives geometric irreducibility. The normalized traces are real by $x\mapsto-x$ (complex conjugation multiplies both $S_K$ and $A_K$ by $\chi_K(-1)$), hence self-duality follows from purity and Chebotarev. In odd rank the form is symmetric; the arithmetic determinant is trivial for this normalization by Katz \cite[Section 1]{g2} (in particular, it has finite order).

For a multiplicative character $\theta$, direct Mellin transformation gives
\[
 \sum_{t\ne0}\theta(t)S_K(t)=g_K(\theta)\sum_{\lambda^7=\chi_K\theta^{-1}}g_K(\lambda).
\]
At $t=0$ the sum is $\sum_{\lambda^7=\chi_K}g_K(\lambda)$. Write $m=p^f-1$, $h=m/2$, $\lambda=\omega^{-a}$ and $\theta=\omega^{-b}$ with $0\le a,b<m$. Stickelberger implies that a sufficient condition for integrality of all normalized traces is
\begin{equation}\label{twist} s_p(a)+s_p(b)\ge f(p-1)/2\quad\text{if }7a+b\equiv h\pmod m.\end{equation}
This condition controls individual summands, so no converse is asserted without ruling out cancellation. Mellin inversion divides by a $p$-adic unit; at $t=0$ use $b=0$. Away from $p$ the normalization is a unit. Thus the condition at all lengths implies finite arithmetic monodromy by Theorem~\ref{thm:witt}.

Put $h_0=(p-1)/2$. The congruence in \eqref{twist} is encoded by eight carry states $c=0,\ldots,7$ with edges
\[
 7u+v+c=h_0+pc',\qquad w=u+v-h_0,\quad 0\le u,v<p.
\]
Indeed $c_0=(7a+b-h)/m$ lies between zero and seven, and the successive divisions reconstruct a cyclic carry sequence. The weight of the cycle is the difference in \eqref{twist}. For each $c,u$, the digit $v$ is uniquely determined by the congruence modulo $p$. The following potentials certify all lengths:
\[
\begin{array}{r|rrrrrrrr}
 p\backslash c&0&1&2&3&4&5&6&7\\\hline
3&-2&-1&-2&-1&0&-1&0&0\\
13&-6&-5&-4&-3&-2&-1&0&0
\end{array}
\]
The minima of $w+L(c)-L(c')$ over outgoing edges are respectively $(0,0,0,0,0,0,0,1)$ and $(0,0,0,0,0,0,0,5)$. Thus 128 integer checks prove finiteness in both characteristics, independently of group classification.

The contrast with the original proofs of Katz~\cite[Theorems 4.13 and
4.14]{g2} is especially striking here. Those proofs rely on the prior
inclusion in $G_2$, a structural reduction to finite monodromy or $G_2$
itself, and the computation of fourth or sixth moments to exclude the
latter. In the present proof no such reduction is needed: the two
potentials on the same eight-state graph certify all the requisite digit
inequalities, in characteristics $3$ and $13$, by $24$ and $104$ local
checks, respectively. Their verification is independent of the
classification of the subgroups of $G_2$, of character tables and of
moment computations. Thus the graph recovers the finiteness assertions
by a uniform arithmetic procedure. It does not, by itself, distinguish
$\mathrm{PSU}_3(3)$ from $\mathrm{PSL}_2(13)$ or identify the arithmetic
monodromy group. The identifications below are due to Katz.

The geometric groups are $PSU_3(3)$ of order 6048 for $p=3$, and $PSL_2(13)$ of order 1092 for $p=13$, by Katz \cite[Theorems 4.13--4.14]{g2}. Over the prime field the arithmetic group is $G_2(2)=PSU_3(3).2$ for $p=3$, and equals $PSL_2(13)$ for $p=13$. The distinction is important for arithmetic Frobenius moments. In particular, the original fourth-moment and sixth-moment arguments used to establish finiteness in \cite{g2} can be replaced by the two eight-state certificates above; the finite-subgroup recognition (see \cite{cw}) remains a separate step. In the other admissible characteristics Katz identifies the group as $G_2$. The spectral interpretation of the exceptional inclusion is that the third exterior power has an invariant alternating form: its trace is the ghost expression in Section~\ref{sec:witt}. More precisely, for $R=\bigwedge^3\mathcal H$, the trace formula and the weight estimate of \cite{deligne} give
\[
 |K|^{-1}\sum_{t\in K}\Tr(\mathrm{Frob}_{K,t}|R)
 =\Tr(F^f|R_{G_{\rm geom}})+O(\dim H_c^1(R)|K|^{-1/2}).
\]
One must retain the arithmetic Frobenius action on the coinvariants; the main term is not automatically their dimension. A nonzero invariant alternating three-form in the open $GL_7$-orbit (a stable three-form), compatible with the orthogonal structure and orientation, yields containment in $G_2$ by the classical stabilizer description; see \cite[Section 4]{g2}. The ghost identity provides the exact tensor-character computation, but by itself neither establishes the invariant nor distinguishes the finite subgroups. We use Katz's identification rather than claim an independent proof of these classification steps. The rank-six Airy groups in the preceding table at these same primes are different.

\section{Reproducible algorithm and scope}
The following Python code constructs potentials or detects negative cycles. The initial distances are zero, corresponding to an auxiliary source. It uses exact integers only.
\begin{lstlisting}
def potential(n, edges):
    L = [0]*n
    for i in range(n):
        changed = False
        for c,v,w in edges:
            if L[v] > L[c]+w:
                L[v] = L[c]+w
                changed = True
        if not changed: return L
    return None  # negative cycle

def airy(p,d):
    edges=[]
    for c in range(d):
        for a in range(p):
            v,b=divmod(d*a+c,p)
            edges.append((c,v,p-1+2*(a-b)))
    return potential(d,edges)

def hyper(p,N,D):
    edges=[]
    for c in range(N):
        for d in range(D):
            for a in range(p):
                v,b=divmod(N*a+c,p)
                z,h=divmod(D*a+d,p)
                edges.append((c*D+d,v*D+z,a+b-h))
    return potential(N*D,edges)

def twisted(p):
    edges=[]; h=(p-1)//2
    for c in range(8):
        for u in range(p):
            v=(h-7*u-c)%p
            z=(7*u+v+c-h)//p
            edges.append((c,z,u+v-h))
    return potential(8,edges)
assert hyper(3,23,4) is not None
assert all(twisted(p) is not None for p in (3,13))
for d in range(3,11):
    print(d,[p for p in (2,3,5,7,11,13,17,19)
             if p<2*d+1 and d%p and airy(p,d) is not None])
\end{lstlisting}
The algorithmic contribution is a finite-state proof of the universal quantifier in the integrality criterion. The Witt formulation organizes spectral and tensor operations, but the improvement in degree bounds requires the Mellin factorization and digit arithmetic. Extending the construction to arbitrary hypergeometric parameters requires a separate analysis of rational shifts, trivial characters and cancellations. Group recognition is a distinct problem; the present examples show how spectral signatures can interface with existing recognition theorems.


\begin{thebibliography}{99}
\bibitem{effective} A. Rojas-Le\'on, An effective criterion for finite monodromy of $\ell$-adic sheaves, Vietnam J. Math. 51 (2023), 703--713. arXiv:2207.07155.
\bibitem{airy} A. Rojas-Le\'on, Finite monodromy of some families of exponential sums, \emph{J. Number Theory} \textbf{197} (2019), 37--48. \href{https://doi.org/10.1016/j.jnt.2018.06.012}{doi:10.1016/j.jnt.2018.06.012}. arXiv:1711.01584.
\bibitem{co2} N. M. Katz, A. Rojas-Le\'on and P. H. Tiep, Rigid local systems with monodromy group the Conway group $Co_2$, \emph{Int. J. Number Theory} \textbf{16} (2020), no. 2, 341--360. \href{https://doi.org/10.1142/S1793042120500189}{doi:10.1142/S1793042120500189}. arXiv:1811.05712.
\bibitem{kt} N. M. Katz and P. H. Tiep, Exponential Sums, Hypergeometric Sheaves, and Monodromy Groups, Annals of Mathematics Studies 220, Princeton University Press, 2025.
\bibitem{g2} N. M. Katz, Notes on $G_2$, determinants, and equidistribution, Finite Fields Appl. 10 (2004), 221--269.
\bibitem{g2hypergeom}
N. M. Katz, $G_2$ and hypergeometric sheaves,
\emph{Finite Fields Appl.} \textbf{13} (2007), 175--223.
\bibitem{katz} N. M. Katz, Gauss Sums, Kloosterman Sums, and Monodromy Groups, Annals of Mathematics Studies 116, Princeton, 1988.
\bibitem{rigid} N. M. Katz, Rigid Local Systems, Annals of Mathematics Studies 139, Princeton, 1996.
\bibitem{deligne} P. Deligne, La conjecture de Weil II, Publ. Math. IHES 52 (1980), 137--252.
\bibitem{laumon} G. Laumon, Transformation de Fourier, constantes d'\'equations fonctionnelles et conjecture de Weil, Publ. Math. IHES 65 (1987), 131--210.
\bibitem{stick} L. Stickelberger, Ueber eine Verallgemeinerung der Kreistheilung, Math. Ann. 37 (1890), 321--367.
\bibitem{hd} H. Davenport and H. Hasse, Die Nullstellen der Kongruenzzetafunktionen in gewissen zyklischen F\"allen, J. Reine Angew. Math. 172 (1935), 151--182.
\bibitem{witt} M. Hazewinkel, Witt vectors. Part 1, Handbook of Algebra 6 (2009), 319--472.
\bibitem{ene} R. P\'erez-Marco, The e\~ne product over a commutative ring, preprint, arXiv:1911.09140.
\bibitem{bpr} D. Barsky, R. P\'erez-Marco and J.-P. Ramis, A natural e\~ne product construction of the Big Witt ring, preprint, \href{https://arxiv.org/abs/2606.01395}{arXiv:2606.01395} (2026).
\bibitem{cw} A. M. Cohen and D. B. Wales, Finite subgroups of $G_2(\mathbb C)$, Comm. Algebra 11 (1983), 441--459.
\bibitem{bf} R. Bellman, On a routing problem, Quart. Appl. Math. 16 (1958), 87--90.
\end{thebibliography}
\end{document}